\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,68,95}
\usepackage[colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,unicode]{hyperref}
\hypersetup{pdftitle={Local Convergence and Minimal Semialgebraic Realizations of Analytic Orbits},pdfauthor={Etsuo Kato}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\title{\LARGE\bfseries Local Convergence and Minimal Semialgebraic Realizations of Analytic Orbits}
\author{Etsuo Kato}
\date{2 January 2027}
\numberwithin{equation}{section}
\begin{document}
\lefthyphenmin=2
\righthyphenmin=3
\hyphenation{identities criterion arXiv}
\maketitle
\begin{abstract}
We study the minimum number of state coordinates needed to reproduce one convergent analytic orbit from some point onward. For semialgebraic updates and observations over the reals, the minimum equals the transcendence degree $m$ of the iterate field. Over the real algebraic numbers the formula holds for eventually algebraic outputs, and all other tails have infinite dimension. Ax's differential theorem gives infinite dimension for nonterminating orbits of $x\mapsto x+\sin x$ converging to $\pi$ and of $x\mapsto x(2-\log x)$ converging to $e$. With a common limit and a common Taylor jet of any given finite length, rational-valued examples realize every dimension from two to infinity. Algebraic outputs also allow any positive limit degree at each finite dimension $m\ge2$. A rational realization exists exactly when $m$ is finite and the limit degree is one. In that case, if $m=1$, one coordinate suffices over every coefficient field containing the tail. For each $m\ge2$ the optimal bound for orbits admitting a rational realization over the reals is $m+1$.

\end{abstract}

\section{From error cancellation to exact reproduction}\label{sec:1}

Let $r=\alpha-x$. A functional identity may make $G(r)$ accessible from $x$ even when $\alpha$ is unavailable. For an integer $p\ge2$ and $G(r)=r+cr^p+O(r^{p+1})$, the update $x^+=x+G(r)$ leaves error $-cr^p+O(r^{p+1})$. Thus $c\ne0$ gives exact order $p$. More generally let $r=\phi(\alpha)-\phi(x)$ for a local $C^1$ diffeomorphism. If $u=r+O(r^p)$ and $\phi(x^+)-\phi(x)=u+O(u^q)$ as $x\to\alpha$, with integer $q\ge2$, then $r^+=O(r^{\min(p,q)})$ by subtraction. Local equivalence of the two error scales transfers the bound to $x$.

For instance, $\sin(\pi-x)=\sin x$ gives the familiar cubic iteration $x^+=x+\sin x$~\cite{Sze}. Truncating the inverse sine gives higher odd orders~\cite{Schiessl} (Appendix~\ref{sec:A}). How many real coordinates would an algebraic implementation need to reproduce the outputs exactly? We count coordinates, with no bound on their bit precision. Corollary~\ref{th:3.2} rules out every finite semialgebraic realization of a nonterminating orbit converging to $\pi$ for these iterations. In contrast, the polynomial recurrence in Example~\ref{th:4.4} needs just two coordinates even though its one-step scalar law is transcendental.

The link between minimal dimension and transcendence degree has precedents in realization theory. For discrete-time polynomial response maps, Sontag~\cite[\S~8.1 of the revised thesis]{Sontag} uses generators of a finitely generated observation field to obtain rational formulas in at most $m+1$ coordinates in characteristic zero, where $m$ is the dimension of the canonical realization. He points out that poles can obstruct evaluation. Němcová and van Schuppen~\cite{NemcovaSchuppen} use the observation field to define minimal rational realizations. For continuous-time Nash systems, Němcová and Petreczky~\cite[Theorem~6.1]{NemcovaPetreczky} characterize local realizability after an input shift and identify the minimal dimension with the transcendence degree of the observation algebra.

For continuous-time input--output equations, Forsman~\cite{Forsman}, Pavlov and Pogudin~\cite{PavlovPogudin}, and Falkensteiner, Pavlov and Sendra~\cite{FalkensteinerEtAl} relate rational realizations to rational parametrizations. Section~\ref{sec:8} explains how the geometric obstruction changes when the data consist of a single discrete orbit.

Here there are no inputs. One accumulating output tail determines all polynomial identities among the analytic iterates. Real root selection then implements the shift, even over real algebraic parameters when the limit itself is transcendental. Sections~\ref{sec:4}--\ref{sec:6} vary the dimension and limit degree while controlling the local dynamics. Section~\ref{sec:7} relates the problem to polynomial and rational recursive sequences~\cite{CadilhacEtAl,ClementeEtAl}. Analyticity excludes poles on a sufficiently late tail, and evaluation on that tail gives descent to its coefficient field. Section~\ref{sec:8} counts ambient coordinates, which can exceed the intrinsic dimension of the algebraic state variety. We require neither a uniform initialization procedure nor recovery from noisy data.

\section{The dimension theorem}\label{sec:2}

Let $T$ be a nonconstant real analytic germ fixing $\alpha$. Suppose $x_n\to\alpha$. Assume that eventually $x_{n+1}=T(x_n)$ and $x_n\ne\alpha$. We call such an orbit nonterminating. Every tail contains infinitely many distinct terms, so $T$ cannot be the identity germ. Write $\mathbb A=\overline{\mathbb Q}\cap\mathbb R$. For $k=\mathbb R$ or $\mathbb A$, a realization consists of an initial $s_0\in k^D$ and semialgebraic maps $R,h$ defined over $k$ such that
\[
s_{j+1}=R(s_j),\qquad h(s_j)=x_{n_0+j}\quad(j\ge0).
\]
Partial maps defined on the required states suffice. We define the semialgebraic realization dimension $D_k$ by minimizing $D$ over all offsets and initializations, writing $D_k=\infty$ if none exists. The initial state may contain several consecutive outputs. Let $X_0=x$ be the coordinate germ and $X_j=T^{\circ j}(x)$. For any subfield $k\subseteq\mathbb R$ set
\[
K_n(k)=k(X_0,\ldots,X_n),\qquad
K_\infty(k)=\bigcup_n K_n(k),\qquad m_k=\operatorname{trdeg}_k K_\infty(k)
\]
inside the field of meromorphic germs. A specialized output $x_j$ is a number. The generator $X_j$ is a function. With the shift given by composition with $T$, finite $m_k$ is the order of this difference-algebraic extension. We also use its classical limit degree~\cite{Levin,ChatzidakisHrushovski} in Section~\ref{sec:6}.

\begin{theorem}\label{th:2.1}
We have $D_{\mathbb R}=m_{\mathbb R}$. If some tail consists of real algebraic numbers, then $D_{\mathbb A}=m_{\mathbb A}=m_{\mathbb R}$. Otherwise $D_{\mathbb A}=\infty$.
\end{theorem}

\begin{proof}
Composition with $T$ gives an injective endomorphism $\sigma$ of the iterate field. If $X_j$ is the first generator algebraic over its predecessors, applying $\sigma$ repeatedly makes each subsequent generator algebraic over the preceding field. Consequently
\[
\operatorname{trdeg}_k K_n(k)=\min(n+1,m_k).
\]
For a realization with $D$ coordinates consider the semialgebraic map with coordinates $h,h\circ R,\ldots,h\circ R^D$ on its common domain. Its image has dimension at most $D$ by semialgebraic dimension theory~\cite[\S~2.8]{BochnakEtAl}. The dimension bound holds over any real closed field. Here we can work in $\mathbb R$ throughout, keeping the defining coefficients in $k$ by quantifier elimination. An empty-interior semialgebraic subset of $\mathbb R^{D+1}$ lies in a polynomial zero set over the defining field. Indeed a finite sign decomposition must impose a nontrivial equality on each nonempty piece, and we may multiply the corresponding polynomials. The resulting relation holds on all late windows. The analytic identity theorem at $\alpha$ makes it a relation on $X_0,\ldots,X_D$. This proves the lower bound.

For the upper bound let $m=m_k<\infty$, assuming an algebraic tail when $k=\mathbb A$. Clear denominators in the minimal polynomial of $X_m$ over $K_{m-1}(k)$. Along the curve of the first $m$ outputs the leading coefficient and discriminant are nonzero analytic germs, by independence and separability. On each sufficiently short punctured side of $\alpha$ they never vanish. The rank of $X_m$ among the ordered real roots is therefore constant on that side. Selection by a fixed rank is semialgebraic over $k$ by quantifier elimination. Shift the window and append this root. The initial window may be taken arbitrarily late.

Over $\mathbb R$ one may test the side using $\alpha$. For the algebraic case we need the following descent observation. Suppose all sufficiently late outputs belong to a subfield $F\subseteq\mathbb R$. Fix finitely many monomials in a fixed window. The space of real linear relations among their germs has a basis consisting of vectors in $F$. Indeed, choose a common neighborhood of analyticity for these finitely many functions. Evaluate the monomials on all sufficiently late windows in this neighborhood. A germ relation holds throughout the neighborhood by analytic continuation, and the converse follows by accumulation at $\alpha$. Thus the relation space is the kernel of the evaluation rows. Finitely many rows span their real row space, so row reduction over $F$ gives the claimed basis. In particular $m_F=m_{\mathbb R}$.

Now assume the tail lies in $\mathbb A$ and take $k=\mathbb A$. For $m=1$ take an irreducible relation $P(X_0,X_1)=0$ over $\mathbb A$. Since $T$ is not the identity, $P(Y,Y)$ is a nonzero polynomial in an indeterminate $Y$ (otherwise $P$ is a multiple of the diagonal equation) and vanishes at $\alpha$, so $\alpha\in\mathbb A$. For $m\ge2$ the sign of $X_1-X_0$ distinguishes the two sides if the order of $T(x)-x$ is odd. For even order the tail is monotone and lies on one side. Thus the choice needs only algebraic parameters. Finally a single-valued semialgebraic map over the real closed field $\mathbb A$ preserves algebraic inputs, proving necessity.
\end{proof}

\begin{corollary}\label{th:2.2}
All nonterminating orbits of the same germ converging to its fixed point have the same $D_{\mathbb R}$. When this dimension is finite, $D_{\mathbb A}$ equals it exactly for eventually algebraic outputs.
\end{corollary}

\section{A criterion for infinite dimension}\label{sec:3}

\begin{proposition}\label{th:3.1}
Let $f(t)=ct^p+O(t^{p+1})$ be an analytic germ, where $c\ne0$ and $p\ge2$. Suppose a nonconstant complex analytic germ $a$ vanishes at zero and both $a$ and $\exp a$ are algebraic over $\mathbb C(t,f(t))$. Then $t,f(t),\ldots,f^{\circ N}(t)$ are algebraically independent over $\mathbb C$ for every $N$.
\end{proposition}

\begin{proof}
Put $r_j=f^{\circ j}(t)$ and $u_j=a(r_j)$ for $0\le j<N$. Their orders $\operatorname{ord}_0(a)p^j$ are distinct, so they are rationally independent modulo constants. In $\mathbb C((t))$ the derivation has constants $\mathbb C$, and the derivative matrix has rank one for $N>0$. Ax's differential theorem~\cite{Ax} gives transcendence degree at least $N+1$ for the field generated by the $u_j,\exp u_j$ over $\mathbb C$. These elements are algebraic over $\mathbb C(r_0,\ldots,r_N)$ by substitution. The latter has just $N+1$ generators. The case $N=0$ is immediate.
\end{proof}

The order argument uses $p\ge2$. For $p=1$ all the orders coincide, so this proof gives no independence test.

\begin{corollary}\label{th:3.2}
Let $P$ be a real polynomial with $P(0)=0$ and $P'(0)=1$. Nonterminating orbits converging to $\pi$ under $x^+=x+P(\sin x)$ have $D_{\mathbb R}=\infty$. The same holds for nonterminating orbits converging to $e$ under $x^+=x(2-\log x)$.
\end{corollary}

\begin{proof}
In the first case $t=\pi-x$ gives $f=t-P(\sin t)$. This germ has order at least two and is nonzero since a periodic entire function cannot equal $t$. The element $\sin t$ is algebraic over the adjacent pair, and $z=\exp(it)$ satisfies $z^2-2i\sin(t)z-1=0$. Apply Proposition~\ref{th:3.1} with $a=it$. In the second case the update is Newton's method for $\log x-1=0$. The error $t=1-\log x=x^+/x-1$ satisfies $t^+=t-\log(1+t)$. Use $a=\log(1+t)$. Any realization of the original sequence would realize the error using $h(R(s))/h(s)-1$ on the same state, since the output is eventually nonzero. Theorem~\ref{th:2.1} applied to each error orbit gives the conclusion.
\end{proof}

\section{Polynomial systems of prescribed dimension}\label{sec:4}

Fix integers $p,m\ge2$ and $M\ge2$. The parameter $M$ controls the Taylor coefficients shared by the examples in Section~\ref{sec:5}. Put $q=m-1$ and set
\[
b_j=1+(j-1)p\quad(1\le j\le q),\qquad
e_j=M+j-2\quad(2\le j\le q).
\]
In particular $b_1=1$. Write $t_n=2^{-p^n}$ for the first state coordinate at time $n$. Start at $t=1/2$, $y_j=0$ and use
\begin{equation}
t^+=t^p,\qquad y_j^+=y_j+t^{b_j},\qquad
\Omega_m(t,y)=y_1-\sum_{j=2}^q t^{e_j}y_j.\label{eq:4.1}
\end{equation}
Define $H_j(t)=\sum_{k\ge0}t^{b_jp^k}$ on the unit disk and $A_j=H_j(1/2)$. The identity $H_j(t^p)=H_j(t)-t^{b_j}$ gives $y_j=A_j-H_j(t)$ along the orbit. Write $X(t)$ for the resulting output function and $\alpha_p=A_1$. Since $\alpha_p-X(t)=H_1(t)+O(t^M)$, we have $X'(0)=-1$. Thus $T(x)=X((X^{-1}(x))^p)$ defines the scalar germ $T_{p,m,M}$, with indices suppressed. Indeed, $x_n=X(t_n)$, and local injectivity at zero gives $x_n\ne\alpha_p$ and $x_{n+1}=T(x_n)$ for all sufficiently large $n$. All outputs are rational, $x_0=0$, and the signed error satisfies $r^+=r^p+O(r^{p+1})$.

The series here belong to the classical theory of Mahler functions~\cite{Nishioka}. See~\cite{LoxtonPoorten} for related independence questions about Fredholm series and~\cite{Kempner,Adamczewski} for the transcendence of the Kempner number ($p=2$). We include proofs for the precise family used below.

\begin{lemma}\label{th:4.1}
The $H_j$ are algebraically independent over $\mathbb C(t)$.
\end{lemma}

\begin{proof}
Suppose there is a nonzero relation $P(t,Y)\in\mathbb C(t)[Y_1,\ldots,Y_q]$ with $P(t,H(t))=0$. Its total $Y$-degree $s$ is positive. Choose such a relation monic in its leading monomial with that monomial least in graded lexicographic order. With $B=(t^{b_j})_j$, the polynomial $P(t^p,Y-B)-P(t,Y)$ vanishes at $Y=H(t)$ and has smaller leading monomial if nonzero. It must vanish identically by minimality. The coefficients of the top homogeneous part $P_s$ are invariant under $t\mapsto t^p$, hence constant by degree. Comparing degree $s-1$ yields
\[
P_{s-1}(t^p,Y)-P_{s-1}(t,Y)=\sum_j t^{b_j}\partial_jP_s(Y).
\]
Some coefficient on the right is nonzero because some $\partial_jP_s$ is nonzero and the powers $t^{b_j}$ are distinct. The corresponding rational function $U(t)$ on the left has no nonzero finite pole, since the finite set of such poles would equal its full inverse image under powering. A pole at zero would increase in order. Thus $U$ is polynomial. The positive degree of $U(t^p)-U(t)$ is divisible by $p$, whereas every $b_j$ is congruent to one modulo $p$.
\end{proof}

\begin{lemma}\label{th:4.2}
The number $\alpha_p$ is transcendental.
\end{lemma}

\begin{proof}
We give the auxiliary polynomial argument for this Mahler series. Suppose $\alpha_p$ has degree $\delta$. Choose $N>2\delta$ and a nonzero integral polynomial $Q$ of degree at most $N$ in each variable such that $Q(t,H_1(t))$ vanishes to order at least $N^2$. There are $(N+1)^2$ unknowns and only $N^2$ rational linear conditions. Lemma~\ref{th:4.1} ensures the series is nonzero. At $t_n=2^{-p^n}$ its value is eventually nonzero and $O(t_n^{N^2})$. Here $H_1(t_n)=\alpha_p-\sum_{k<n}t_k$. Multiplication by $c^N2^{2Np^n}$ clears denominators, where $c$ is a positive integer with $c\alpha_p$ integral. All other conjugates before multiplication are bounded independently of $n$. Taking the nonzero integral norm gives a lower bound $C_N2^{-2N\delta p^n}$ for the original absolute value, a contradiction.
\end{proof}

\begin{lemma}\label{th:4.3}
The first $m$ observations as germs in $t$ are algebraically independent over $\mathbb C$. This remains true if the observation at step $k$ is changed by $g(t^{p^k})$, where $g$ is analytic at zero, algebraic over $\mathbb C(t)$ and $O(t^M)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{th:4.1} the state variables are independent over $\mathbb C$. Treat them as indeterminates. Row $k$ of the observation Jacobian, $0\le k\le q$, has $y$-columns $1,-t^{e_2p^k},\ldots,-t^{e_qp^k}$. The correction depends only on $t$ and so does its derivative, which is algebraic over $\mathbb C(t)$. The $y_j$ remain independent over this algebraic extension. In the $t$-column the coefficient of $y_2$ is $-e_2p^kt^{e_2p^k-1}$. Thus for $q\ge2$ the coefficient of $y_2$ in the determinant reduces, up to a nonzero factor, to a determinant with exponents $0,e_2,\ldots,e_q,e_2$ and last-column weights $p^k$. The least power pairs the largest exponents with the smallest row weights by strict rearrangement. Indeed, swapping any strictly increasing pair of assigned exponents decreases the sum of exponent times row weight. The zero exponent goes to row $q$, the two copies of $e_2$ to rows $q-2,q-1$, and all larger exponents to the remaining rows in decreasing order. The two minimizing permutations have opposite signs. Their combined weight is $\pm(p^{q-1}-p^{q-2})\ne0$. For $q=1$ the difference of the observations is $t+g(t^p)-g(t)$ with derivative one at zero. The Jacobian criterion in characteristic zero applies in the finite separable extension containing the corrections.
\end{proof}

Substitution $x=X(t)$ identifies successive iterates with the observations because $X'(0)=-1$ (also for the corrected parametrization). For real corrections all observations are algebraic over $\mathbb R(t,y_1,\ldots,y_q)$, which gives the matching upper bound. Consequently $m_{\mathbb R}=m$, and for $m\ge2$ the scalar germ is transcendental over $\mathbb R(x)$.

\begin{example}\label{th:4.4}
For $m=2$ the output is $y_1$ and $t_n=x_{n+1}-x_n$. Eliminating $t_n$ gives
\[
x_0=0,\qquad x_1=\tfrac12,\qquad
x_{n+2}=x_{n+1}+(x_{n+1}-x_n)^p.
\]
The outputs are the partial sums of the series defining $\alpha_p$. Lemma~\ref{th:4.3} and Theorem~\ref{th:2.1} give $D_{\mathbb A}=D_{\mathbb R}=2$. In particular no one-coordinate semialgebraic system can reproduce even a tail of this recurrence.
\end{example}

\section{What a finite Taylor expansion cannot determine}\label{sec:5}

\begin{theorem}\label{th:5.1}
For integers $p\ge2$ and $L\ge1$ there is a family of rational sequences starting at zero with common limit $\alpha_p$, common error coefficient one at order $p$, and a common $L$-jet of the scalar map. Here the $L$-jet consists of the Taylor coefficients through degree $L$ at $\alpha_p$. Their dimensions $D_{\mathbb A}=D_{\mathbb R}$ range over $2,3,\ldots,\infty$.
\end{theorem}

\begin{proof}
Choose $M>L$. If $F,G$ are tangent to the identity and differ by $O(t^M)$, their inverses differ by $O(r^M)$ by local inversion. Raising those inverses to power $p$ makes the difference $O(r^{M+p-1})$. Changing the outer function contributes $O(r^{Mp})$. Hence
\begin{equation}
F((F^{-1}(r))^p)-G((G^{-1}(r))^p)=O(r^{M+p-1}).\label{eq:5.1}
\end{equation}
Apply this to $F=\alpha_p-X$ and $G=H_1$ in Section~\ref{sec:4}. In fact, no eventually algebraic orbit in our setting with limit $\alpha_p$ can have dimension one. The fixed point argument in Theorem~\ref{th:2.1} would make $\alpha_p$ algebraic, contradicting Lemma~\ref{th:4.2}.

For infinite dimension put $s_n=\sum_{j<n}t_j$ and construct $x_n=s_n+g(t_n)$ using
\[
g(t)=\sum_{n\ge1}c_n t^M\prod_{j<n}(t-t_j).
\]
Enumerate all nonzero rational polynomials in all finite positive numbers of variables, each infinitely often. Assign to each a fresh consecutive block of indices starting with index one and continuing without gaps. Use a block of length equal to the number of variables of the assigned polynomial. With all earlier coefficients fixed, the map from the block coefficients to its outputs is affine lower triangular. The diagonal entry at index $n$ is $t_n^M\prod_{0\le j<n}(t_n-t_j)\ne0$. Future terms vanish there. Choose rational coefficients in an open box about zero small enough that each term has supremum below $2^{-n}$ on $|t|\le3/4$. Within the box avoid the zero locus of the assigned polynomial in the outputs. This is possible by invertibility and density.

Uniform convergence on $|t|\le3/4$ gives analyticity in the interior and $g(t)=O(t^M)$. All $t_n$ lie there, each $g(t_n)$ is a finite rational sum, and $g(1/2)=0$. Since $X=\alpha_p-H_1+g$ has $X'(0)=-1$, the nonzero $t_n$ eventually give $x_n\ne\alpha_p$ and the scalar law $T(x)=X((X^{-1}(x))^p)$. Equation \eqref{eq:5.1} gives the required common jet. Every rational relation fails arbitrarily late. The descent argument in Theorem~\ref{th:2.1} excludes a real relation as well.
\end{proof}

The common jet is chosen by the construction. No assertion is made about an arbitrary prescribed jet. The family may depend on $L$.

\section{Simultaneous prescription of the limit degree}\label{sec:6}

When $m_k<\infty$, the degrees $[K_{n+1}:K_n]$ (finite for $n\ge m_k-1$) eventually stabilize. Indeed $K_{n+2}=K_{n+1}\sigma K_{n+1}$ and $\sigma K_n\subset K_{n+1}$, so base extension makes the next degree no larger. Denote the eventual value by $d$.

\begin{theorem}\label{th:6.1}
For integers $p,m\ge2$, $d\ge1$ and $L\ge1$, the finite-dimensional examples of Theorem~\ref{th:5.1} can be modified to have limit degree $d$ over both $\mathbb A$ and $\mathbb R$, retaining the common initial output, limit, order, leading coefficient and $L$-jet. The outputs are real algebraic numbers.
\end{theorem}

\begin{proof}
Add $g(t)=t^M(1-2t)((1-t/2)^{1/d}-1)$ to $\Omega_m$ in \eqref{eq:4.1}, choosing the branch equal to one for the radical at zero. Take $M>L$. Since $g(1/2)=0$ and $g(t)=O(t^{M+1})$, the initial output stays zero and Lemma~\ref{th:4.3} and \eqref{eq:5.1} apply. The positive radical at every $t_n$ is real algebraic. Write $X$ for the corrected parametrization and take either $k=\mathbb A$ or $k=\mathbb R$, with $K_n=K_n(k)$. Identify the iterate fields with their images under substitution $x=X(t)$. Put
\[
B=k(t,y_1,\ldots,y_q),\quad z_j=(1-t^{p^j}/2)^{1/d},\quad B_n=B(z_0,\ldots,z_n).
\]
The polynomials under the radicals have simple zeros on distinct circles of radii $2^{1/p^j}$. At a new zero, work over algebraically closed constants and use the corresponding discrete valuation with the $y_j$ independent. Earlier radicals are roots of units with separable reduction, so adjoining them is unramified there. The new binomial is Eisenstein. The degree is therefore $d$ even after extending constants, and hence over the original field.

Each $z_j$ can be recovered from the corresponding observation and $B$ by division by a nonzero germ. Thus $B_n=BK_n$. For $n\ge m-1$ both $B_n$ and $K_n$ are finitely generated over $k$ and have transcendence degree $m$ by Lemma~\ref{th:4.3}, so $\iota_n=[B_n:K_n]$ is finite. Base extension gives $\iota_{n+1}\le \iota_n$. The tower identity
\[
d \iota_n=\iota_{n+1}[K_{n+1}:K_n]
\]
gives the result once $\iota_n$ stabilizes.
\end{proof}

\section{Rational realizations and the arithmetic question}\label{sec:7}

Let $F\subseteq\mathbb R$ be a subfield containing every sufficiently late output. A rational realization over $F$ uses a state in $F^D$ and rational functions over $F$ for the update and observation, with denominators nonzero at every visited state. A scalar rational recurrence of length $\ell\ge1$ means that for some $A,B\in F[Y_0,\ldots,Y_{\ell-1}]$,
\begin{equation}
x_{n+\ell}=\frac{A(x_n,\ldots,x_{n+\ell-1})}{B(x_n,\ldots,x_{n+\ell-1})},
\qquad B(x_n,\ldots,x_{n+\ell-1})\ne0
\label{eq:7.1}
\end{equation}
for all sufficiently large $n$.

\begin{proposition}\label{th:7.1}
Under the hypotheses of Section~\ref{sec:2} the following are equivalent.

\begin{enumerate}
\item $K_\infty(F)$ is finitely generated as a field over $F$.
\item $m_F$ is finite and the limit degree over $F$ is one.
\item The tail has a scalar rational recurrence over $F$.
\item The tail has a finite-dimensional rational realization over $F$.
\end{enumerate}

When these conditions hold, a rational realization with at most $m_F+1$ coordinates exists. The value of $m_F$ is independent of the subfield containing the tail. When $m_F<\infty$, the same holds for the limit degree.
\end{proposition}

\begin{proof}
Write $K_j=K_j(F)$. Finite generation is equivalent to $K_\infty=K_N$ for some $N$, which is equivalent to (2). In that case $X_{N+1}\in K_N$. Write it as a quotient of polynomials in the first $N+1$ generators. Its denominator is a nonzero analytic germ, hence has no zeros on a sufficiently small punctured neighborhood of $\alpha$. Evaluation gives \eqref{eq:7.1}. Shifting a window of length $\ell$ and appending the quotient proves (3) implies (4).

Suppose (4) holds, with states $s_j$. The Zariski closures over $F$ of the sets $\lbrace s_j:j\ge a\rbrace$ stabilize as $a$ increases, by Noetherianity. Choose an irreducible component $V$ over $F$ of the stable closure. Every sufficiently late state tail meets $V$ densely, since deleting the other components leaves a dense open subset of $V$ open in the stable closure.

For each $i\ge0$ the expression $h_i=h\circ R^i$ defines an element of $F(V)$. Indeed, composing the given formulas without canceling factors gives denominators nonzero at all visited states. Since the visits to $V$ are dense in $V$, none of these denominators vanishes identically on $V$. For every polynomial $Q$ over $F$ we have
\[
Q(h_0,\ldots,h_r)=0\ \text{in }F(V)
\quad\Longleftrightarrow\quad
Q(X_0,\ldots,X_r)=0\ \text{as a germ}.
\]
In the forward direction, evaluation along arbitrarily late visits to $V$ gives zeros accumulating at $\alpha$, with infinitely many distinct first outputs. In the reverse direction all sufficiently late windows satisfy the relation, so density gives the identity on $V$. No invariance of the chosen component under $R$ is required.

Thus $X_i\mapsto h_i$ embeds $K_\infty$ in $F(V)$. Every intermediate field of a finitely generated field extension is finitely generated, a fact also used in~\cite{ClementeEtAl}. Indeed, take a transcendence basis $S$ of $K_\infty/F$ and extend it by $W$ to one of $F(V)/F$. Then $W$ is independent over $K_\infty$ and
\[
[K_\infty:F(S)]=[K_\infty(W):F(S,W)]\le [F(V):F(S,W)]<\infty.
\]
This proves (1).

For the coordinate bound we adapt the generator argument in~\cite[revised thesis, \S~8.1]{Sontag}. Take $N$ minimal with $K_N=K_\infty$ and put $m=m_F$. Since $K_N=K_\infty$ has transcendence degree $m$, we have $N\ge m-1$. If equality holds, the first $m$ observations already give a rational update by \eqref{eq:7.1}. Otherwise proceed as follows. The extension $K_N/K_{m-1}$ is finite separable. Since $F$ is infinite, the primitive element theorem gives a generator $w$ that is an $F$-linear combination of $X_m,\ldots,X_N$. Use $(X_0,\ldots,X_{m-1},w)$ as state functions. Their shifts are rational expressions in these functions over $F$, since $\sigma K_N\subseteq K_N$. The finitely many denominators are nonzero germs. Start sufficiently late to avoid their zeros and to initialize all coordinates in $F$. The observation is the first coordinate.

Finally $m_F=m_{\mathbb R}$ by Section~\ref{sec:2}. For a fixed $n$, the degree of $X_{n+1}$ over $K_n$ is the least possible degree in the last variable of a polynomial relation whose leading coefficient remains nonzero upon evaluating the earlier generators. Given such a real relation, apply the descent argument of Theorem~\ref{th:2.1} to its monomial support. At least one member of the resulting basis over $F$ retains a nonzero leading coefficient germ, since their real linear combination does. Thus each finite step degree agrees with its value over $\mathbb R$, and the same holds for the limit.
\end{proof}

\begin{corollary}\label{th:7.2}
For $d\ge2$, the examples of Theorem~\ref{th:6.1} have semialgebraic realization dimension $m$ but admit no rational realization in any finite dimension, even with arbitrary real parameters and initial state.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{th:7.1} over $\mathbb R$ and use Theorem~\ref{th:6.1}.
\end{proof}

Over $\mathbb Q$, the implication from (4) to (3) gives the conclusion of~\cite[Conjecture~1]{ClementeEtAl} for rational recursive sequences converging nontrivially to a fixed point and eventually following a real analytic scalar law there. A rational observation can be included as an extra state coordinate. If \eqref{eq:7.1} starts at index $a$, a recurrence of length $a+\ell$ valid from index zero simply ignores its first $a$ arguments. This last observation concerns a full rational-valued sequence. The coordinate bound above concerns a tail. For a different special case, holonomic sequences, see~\cite{TabuguiaWorrell}.

\begin{question}\label{th:7.3}
Suppose a tail takes values in a single number field $F\subseteq\mathbb R$ and $D_{\mathbb R}<\infty$. Must it satisfy \eqref{eq:7.1} over $F$? Equivalently, must its limit degree be one? Theorem~\ref{th:6.1} allows the fields of the algebraic outputs to vary. Generic degrees alone do not determine the degrees after specialization.
\end{question}

The exact realization problem also changes if initialization must be computed from one output or if an error tolerance is allowed. We leave these variants open.

\section{The optimal number of rational coordinates}\label{sec:8}

Let $F\subseteq\mathbb R$ be a subfield containing the tail. Write $D^{\mathrm{rat}}_F$ for the least number of coordinates in a rational realization over $F$, with value $\infty$ if none exists. For $m=m_F=m_{\mathbb R}$, Theorem~\ref{th:2.1} and Proposition~\ref{th:7.1} give
\[
m\le D^{\mathrm{rat}}_F\le m+1
\qquad\text{if }D^{\mathrm{rat}}_F<\infty.
\]
\noindent\textbf{Dependence on the coefficient field.} For subfields $F\subseteq F'\subseteq\mathbb R$ containing the tail, every realization over $F$ is also one over $F'$. Thus
\[
D^{\mathrm{rat}}_{\mathbb R}\le D^{\mathrm{rat}}_{F'}\le D^{\mathrm{rat}}_F.
\]
Proposition~\ref{th:7.1} makes finiteness and the value of $m$ independent of the choice of these fields. Consequently, if $D^{\mathrm{rat}}_{\mathbb R}=m+1<\infty$, the upper bound over $F$ forces equality throughout. For $m\ge2$ we leave open whether extending the coefficient field can ever lower the minimum from $m+1$ to $m$.

\medskip\noindent\textbf{Comparison with equation realization.} We count the coordinates in the ambient affine space. The Zariski closure of the visited states can have smaller dimension.

For a continuous-time equation over $\mathbb C$ with no input and one output, Forsman's criterion~\cite{Forsman}, as reported in~\cite[Introduction]{FalkensteinerEtAl}, equates rational realizability with unirationality of the associated hypersurface. For irreducible input--output equations over an algebraically closed field of characteristic zero, Pavlov and Pogudin~\cite[Lemma~3.1 and Theorem~3.2]{PavlovPogudin} relate realizations to dominant rational maps and show that a realizable equation of order $n$ admits an $n$-dimensional realization. The real criterion in~\cite[Theorem~4.1]{FalkensteinerEtAl} imposes compatibility conditions on a real parametrization. These results concern the equation as a whole. For one orbit, the dominant map in the proof of Proposition~\ref{th:7.1} need only come from a component of the state closure. This distinction allows a non-unirational iterate field to occur in a finite rational realization.

\begin{theorem}\label{th:8.1}
If $m=1$ and a rational realization exists, then $D^{\mathrm{rat}}_F=1$ for every subfield $F\subseteq\mathbb R$ containing the tail. For every integer $m\ge2$ there is a nonterminating convergent real analytic orbit with
\[
D_{\mathbb R}=m,\qquad d=1,\qquad D^{\mathrm{rat}}_{\mathbb R}=m+1.
\]
Here $d$ is the limit degree over $\mathbb R$. The examples in Section~\ref{sec:4} without corrections attain the other endpoint $D^{\mathrm{rat}}_{\mathbb R}=m$.
\end{theorem}

\begin{lemma}\label{th:8.2}
Suppose a rational realization exists and write $K=K_\infty(F)$.

\begin{enumerate}
\item If $D^{\mathrm{rat}}_F=m$, there is an $F$-embedding $K\hookrightarrow F(z_1,\ldots,z_m)$ with independent indeterminates $z_i$ (unirationality).
\item If $K$ is purely transcendental over $F$ (rationality), then $D^{\mathrm{rat}}_F=m$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the first case Proposition~\ref{th:7.1} embeds $K$ in $F(V)$ for an irreducible closed subset $V$ of affine $m$-space. Its dimension is at least $m$, so it is the entire space. In the second case write $K=F(w_1,\ldots,w_m)$. The functions $\sigma w_i$ and $X_0$ are rational expressions in the $w_j$ over $F$. Each $w_j$ is itself rational in a finite window of iterates. All denominators are nonzero meromorphic germs and hence finite and nonvanishing on a sufficiently small punctured neighborhood. Evaluation sufficiently late gives an initial state in $F^m$, a rational update and a rational observation. The dimension lower bound gives equality.
\end{proof}

Forsman~\cite[Abstract]{Forsman} also notes additional difficulties in discrete time. In our setting, Lemma~\ref{th:8.2}(1) gives a necessary condition and Lemma~\ref{th:8.2}(2) gives a sufficient condition. For an embedding $\theta:K\hookrightarrow F(z_1,\ldots,z_m)$, a rational update $R$ implementing the shift would have to satisfy $\theta(\sigma f)=\theta(f)\circ R$ for every $f\in K$. The embedding alone supplies neither this update nor an initial state $s_0\in F^m$ above a sufficiently late observation window. Even for a compatible update, the successive states must stay in the domains of the update and observation. For example, the dominant map $z\mapsto z^2$ over $\mathbb R$ has no real point above a negative value. This illustrates the issue for a particular parametrization and does not rule out other parametrizations. We leave the converse of Lemma~\ref{th:8.2}(1) open.

\subsection{The curve case}\label{sec:8.1}

\begin{proof}[Proof for $m=1$]
Fix $F$ as above. By Proposition~\ref{th:7.1}, $K=K_\infty(F)=K_N(F)$ for some $N$. Every element algebraic over $F$ in this field is a constant germ, since it takes values among finitely many roots of a fixed polynomial. Such a constant belongs to $F$ by evaluating its rational expression in $X_0,\ldots,X_N$ at a sufficiently late output. Thus $F$ is algebraically closed in $K$. In characteristic zero this gives a geometrically integral smooth projective curve $C/F$ with function field $K$~\cite[Theorem~53.2.6]{Stacks}. The shift induces a nonconstant morphism $\varphi:C\to C$ with $\varphi^*=\sigma$.

We detail how the convergent orbit lifts. Choose a projective embedding of $C$ over $F$ and write its generic point in a projective chart as $[1:f_1:\cdots:f_s]$, with $f_j\in K$. Evaluating these meromorphic germs and multiplying all coordinates by a common power of $x-\alpha$ makes them analytic with at least one nonzero value at $\alpha$. They define an analytic map $\gamma$ into $C(\mathbb R)$ near $\alpha$. Pullback by $\gamma$ is the given inclusion of $K$ into the germ field. Thus $X_0\circ\gamma(x)=x$ and $\varphi\circ\gamma=\gamma\circ T$ as germs. Evaluating the second identity at $\alpha$ gives $\varphi(c)=c$ for $c=\gamma(\alpha)$. By continuity $\gamma(x_n)\to c$, and the first identity ensures that $\gamma(x_n)\ne c$ for all sufficiently large $n$.

For all sufficiently large $n$, each $f_j(x_n)$ is defined and belongs to $F$ by the same window evaluation. Hence $\gamma(x_n)\in C(F)$, without any assumption on the field of definition of $c$.

If the genus were positive, choose a nonzero holomorphic differential $\omega$ on $C(\mathbb C)$ with $\varphi^*\omega=a\omega$, using an eigenvector of pullback. Integrating $i\omega\wedge\overline\omega$ and changing variables gives $|a|^2=\deg\varphi\ge1$. A local primitive $u$ of $\omega$ vanishing at $c$ satisfies $u\circ\varphi=au$ near $c$. Its zero at $c$ is isolated, even if $\omega(c)=0$. Hence $|u(\gamma(x_n))|$ is eventually positive and nondecreasing, contrary to convergence to zero.

Thus $C$ has genus zero. A late point $\gamma(x_n)\in C(F)$ supplies a divisor of degree one, so $C\simeq\mathbb P^1_F$~\cite[Proposition~53.10.4]{Stacks}. Lemma~\ref{th:8.2}(2) gives $D^{\mathrm{rat}}_F=1$.
\end{proof}

\subsection{An elliptic orbit in every higher dimension}\label{sec:8.2}

\begin{proof}[Proof for $m\ge2$]
Consider the equation
\begin{equation}
z^m+3\sum_{j=1}^{m-1}z^j-3=0.
\label{eq:8.1}
\end{equation}
The left side increases strictly from $-3$ to $3m-5>0$ on $[0,1]$. Let $\lambda$ be the unique root there. The polynomial is Eisenstein at $3$, so $1,\lambda,\ldots,\lambda^{m-1}$ are linearly independent over $\mathbb Q$.

Take the elliptic curve $E:\eta^2=4\xi^3-4\xi-1$ with origin $O$ at infinity. Use its complex uniformization $\mathcal P(t)=(\xi(t),\eta(t))=(\wp(t),\wp'(t))$ with invariants $g_2=4$, $g_3=1$~\cite[Chapter~VI]{Silverman}. Since the invariants are real, conjugation commutes with uniformization. The real axis therefore parametrizes the identity component of $E(\mathbb R)$ with a positive period $\varpi$. Write $\rho=1/\xi$ on $E$. The even function $\rho(\mathcal P(t))$ is $t^2+O(t^6)$, so it equals $\psi(t^2)$ with $\psi$ real analytic and $\psi'(0)=1$. For small $t_0>0$ put
\[
x_n=\rho(\mathcal P(\lambda^n t_0)),\qquad
T(x)=\psi\bigl(\lambda^2\psi^{-1}(x)\bigr).
\]
Then $x_n\to0$ through positive values and $x_{n+1}=T(x_n)$. Substitution $x=\psi(t^2)$ is injective on meromorphic germs and sends $X_j$ to $\rho(\mathcal P(\lambda^j t))$.

\medskip\noindent\textbf{Density.} The analytic arc $t\mapsto(\mathcal P(t),\mathcal P(\lambda t),\ldots,\mathcal P(\lambda^{m-1}t))$ is Zariski dense in $E^m$. Indeed, containment of a small arc in a closed algebraic subset of the projective variety $E^m$ implies containment of the entire real trajectory by analytic continuation. At poles of $\wp$ the map $\mathcal P$ passes through $O$ in the projective curve. Modulo $\varpi$ this trajectory is dense in the real identity torus. To see this, the time average of every nonconstant torus character is zero in the limit, since its frequency is a nonzero integral linear combination of $1,\lambda,\ldots,\lambda^{m-1}$ divided by $\varpi$. Uniform approximation by trigonometric polynomials gives convergence of time averages to Haar averages for every continuous function, which forces density. Finally, each real circle is infinite and hence Zariski dense in $E$, as is their product in $E^m$.

\medskip\noindent\textbf{The iterate field.} Let $Q_0,\ldots,Q_{m-1}$ now denote the coordinate points of $E^m$. Define later points by the group law
\[
Q_{j+m}=3Q_j-3\sum_{i=1}^{m-1}Q_{j+i}.
\]
By \eqref{eq:8.1} these specialize on the arc to $\mathcal P(\lambda^{j+m}t)$. Density identifies the iterate field with the subfield generated by the $\rho(Q_j)$ in $\mathcal M=\mathbb R(E^m)$. The first $m$ are independent because $\rho:E\to\mathbb P^1$ is a finite double cover. Moreover $\mathcal M/K_{m-1}$ is Galois with group of order $2^m$ acting by independent sign changes on the points.

The stabilizer of $\rho(Q_m)$ consists precisely of simultaneous sign changes. Indeed, equality of the two $\rho$-values means equality of the corresponding points up to sign. The two possible sign identities define closed loci covering $E^m$, so irreducibility makes one sign valid everywhere. Comparing the two group homomorphisms $E^m\to E$ on each factor then forces every sign to equal that overall sign, since all coefficients in $Q_m$ are nonzero and nonzero integer multiplication on $E$ is nonconstant. All later $\rho(Q_j)$ are invariant under simultaneous negation. Thus, writing $\epsilon$ for this involution,
\[
K_m=\mathcal M^{\langle\epsilon\rangle}=K_\infty.
\]
This proves $m_{\mathbb R}=m$ and $d=1$. The recurrence from $K_{m+1}=K_m$ uses at most $m+1$ coordinates.

\medskip\noindent\textbf{Obstruction to $m$ coordinates.} By Lemma~\ref{th:8.2}(1), an $m$-coordinate realization would embed $K_\infty$ into $\mathbb R(z_1,\ldots,z_m)$. Projection onto the first two factors embeds $\mathbb R(E^2)^{\langle-1\rangle}$ into $K_\infty$, with $-1$ acting simultaneously. Adjoining $i=\sqrt{-1}$ preserves these embeddings because the ambient rational function field is formally real. Taking invariants commutes with this extension by splitting into real and imaginary parts. We would therefore obtain a dominant rational map from $\mathbb P^m_{\mathbb C}$ to the smooth projective Kummer surface resolving $E_{\mathbb C}^2/\lbrace \pm1\rbrace$.

For clarity, the obstruction uses only a regular two-form~\cite{Huybrechts}. The product of the invariant differentials on the two factors, taken as a wedge, is unchanged by simultaneous negation. It descends away from the sixteen fixed points. Near each such point use additive local coordinates $u,v$ with involution $(u,v)\mapsto(-u,-v)$. On the blowup chart $v=u\tau$ the form is, up to a constant,
\[
du\wedge dv=u\,du\wedge d\tau=\tfrac12\,d(u^2)\wedge d\tau.
\]
The quotient chart has smooth coordinates $u^2,\tau$, and the other chart is symmetric. Thus the resolution carries a nonzero holomorphic two-form. Pullback by the proposed dominant map is nonzero in characteristic zero. Properness of the target makes the map defined at every codimension-one point of the smooth source, so the pulled-back form extends across the remaining subset of codimension at least two. This contradicts $H^0(\mathbb P^m,\Omega^2)=0$, for example by the Euler sequence. This proves the lower bound and completes the proof.
\end{proof}

For $m=2$ one can take $\lambda=(\sqrt{21}-3)/2$. The sequence $1/\wp(\lambda^n t_0)$ needs two real semialgebraic coordinates and three real rational coordinates. Corollary~\ref{th:8.3} below explains why this construction cannot give an algebraic tail.

\newpage
\subsection{Arithmetic of the elliptic examples}\label{sec:8.3}

\begin{corollary}\label{th:8.3}
For every $m\ge2$ in Section~\ref{sec:8.2}, no two consecutive outputs are both algebraic. In particular these orbits have $D_{\mathbb A}=\infty$.
\end{corollary}

\begin{proof}
Suppose $x_n$ and $x_{n+1}$ are algebraic. Set $t=\lambda^nt_0$. The two outputs are positive, so the corresponding $\xi$-coordinates are their reciprocals. The curve equation then makes both $\eta$-coordinates algebraic. Thus $(\mathcal P(t),\mathcal P(\lambda t))$ is a nonidentity algebraic point of the analytic subgroup
\[
\mathcal B=\lbrace (\mathcal P(s),\mathcal P(\lambda s)):s\in\mathbb C\rbrace\subset E(\mathbb C)^2.
\]
In Lie coordinates dual to $d\xi/\eta$ on each factor, the tangent line of $\mathcal B$ is spanned by $(1,\lambda)$. This line is defined over $\overline{\mathbb Q}$ by \eqref{eq:8.1}. Wüstholz's analytic subgroup theorem~\cite{Wustholz} gives a positive-dimensional connected algebraic subgroup of $E^2$ whose Lie algebra is contained in this line. The Lie algebras must agree, so the exponential image $\mathcal B$ lies in that one-dimensional algebraic subgroup. Yet $\mathcal B$ contains the projection of the Zariski-dense arc of Section~\ref{sec:8.2} to the first two factors, which is Zariski dense in $E_{\mathbb C}^2$. This is impossible. The last assertion follows from Theorem~\ref{th:2.1}.
\end{proof}

\begin{question}\label{th:8.4}
For which $m\ge2$ can $D_{\mathbb R}=m$ and $D^{\mathrm{rat}}_{\mathbb R}=m+1$ occur with an eventually real algebraic output sequence? What if the outputs are eventually rational? In both questions the realization may still use arbitrary real constants. By the coefficient-field comparison above, any such example would also require exactly $m+1$ rational coordinates over $\mathbb A$ in the algebraic case and over $\mathbb Q$ in the rational case.
\end{question}

A separate issue is whether unirationality in Lemma~\ref{th:8.2}(1) suffices when $K_\infty(F)$ is not purely transcendental over $F$. The elliptic examples do not decide this, since they fail the necessary condition itself.

\appendix
\section{Recovering higher-order corrections}\label{sec:A}

For analytic $G$ tangent to the identity, the unique polynomial of degree below $p$ satisfying $P(G(r))=r+O(r^p)$ is the truncation of $G^{-1}$, by substitution. For sine the first terms are $u+u^3/6+3u^5/40+5u^7/112$, giving successive orders three, five, seven and nine~\cite{Schiessl}. If $G(\lambda r)=\Delta(G(r))$ with $\lambda>1$, the inverse $F$ satisfies $F(\Delta(u))=\lambda F(u)$. At order $n\ge2$ the unknown coefficient is multiplied by $\lambda^n-\lambda$, hence is determined recursively. If $\Delta(u)=\lambda u+c_pu^p+\cdots$ has its first nonlinear term at $p$, comparison in the original identity gives $[r^p]G=c_p/(\lambda^p-\lambda)$. These local calculations require no assumption about the state dimension.

\section*{AI disclosure}
\begingroup\small

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used throughout the initial research, proof development and verification, literature review, drafting and revision of this manuscript. Codex was also used to prepare and check the \LaTeX{} source and PDF. ChatGPT's contributions include the eigenform argument in Section~\ref{sec:8.1} and the real-period density argument in Section~\ref{sec:8.2}.

Claude Opus 5.6 reviewed successive drafts and checked the typesetting. It proposed the rational realization criterion and the main argument of Proposition~\ref{th:7.1}, the sharpness statement and elliptic example in Theorem~\ref{th:8.1}, the extension of the curve case to subfields, the criteria in Lemma~\ref{th:8.2}, and the application of the analytic subgroup theorem in Corollary~\ref{th:8.3}. It also suggested the comparison of coefficient fields and the clarification about initialization in Section~\ref{sec:8}. Gemini 3.1 Pro reviewed the initial manuscript and subsequent revisions, including the proofs in Sections~\ref{sec:7} and~\ref{sec:8}.

\endgroup

\end{document}